%% file: main.tex
\documentclass[11pt,reqno]{amsart}
\input{publication-style.tex}
\counterwithout{theorem}{section}
\counterwithout{equation}{section}
\newtheorem{maintheorem}{Theorem}

\DeclareMathOperator{\tr}{tr}
\input{metadata.tex}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfsubject={Version \ReleaseVersion},pdfkeywords={\PaperKeywords},pdflang={en}}
\title[\ShortPaperTitle]{\PaperTitle}
\author{\PaperAuthor}
\thanks{\PaperAuthorNote}
\date{\PaperDate}
\begin{document}
\begin{abstract}
For a complex Hadamard matrix \(H\) with roots of unity as entries, the real defect is the dimension of the linearized phase tangent space. The rational defect is the dimension of the span of its rational points. The exact Butson level is the least \(k\) for which row and column phases can make all entries \(k\)th roots of unity. At levels \(1,2,3,4,6\) the defects agree. At every other fixed level the ratio of rational to real defect has infimum zero as the order varies. Both conclusions hold after dephasing whenever the real defect remains positive. The defects are fixed-space dimensions for the closed unitary groups \(C\subseteq G\) generated by the Berezin operator and by all its Galois conjugates, respectively. For \(H\) of order at least two, the ratio for tensor powers of \(H\otimes\overline H\) tends to \(1/[G:C]\), zero for infinite index. Exact finite computations bound the ratio by \(O(1/\log N)\) for ordinary tensor powers of order \(N\) of McNulty and Weigert's isolated fifth-root matrix of order ten.
\end{abstract}
\maketitle

\section{One phase equation in order six}
Let \(\zeta=e^{\pi i/4}\) and let \(H_{aj}=\zeta^{E_{aj}}\), where
\begin{equation}\label{eq:six}
 E=\begin{pmatrix}
 0&0&0&0&0&0\\
 0&0&2&4&4&6\\
 0&2&6&1&5&4\\
 0&4&3&7&1&5\\
 0&4&7&5&3&1\\
 0&6&4&3&7&2
 \end{pmatrix}.
\end{equation}
This is the second representative of the order-six Hadamard matrices with eighth-root entries in the catalogue of Lampio, \"Osterg{\aa}rd and Sz\"{o}ll\H{o}si~\cite{LOS}. Distinct rows are orthogonal, and all entries have modulus one. Suppose we start to change the angles of the entries while preserving those two properties. Number the rows and columns from zero. Keep row zero and column zero fixed and write \(x_1,\ldots,x_5\) for the angular velocities in row \(2\), the third row. Orthogonality to row zero requires
\[
 i(x_1-x_2)+\zeta(x_3-x_4)-x_5=0 .
\]
The real and imaginary parts say that \(x_5=(x_3-x_4)/\sqrt2\) and \(x_1-x_2=-x_5\). Real velocities can have \(x_5\ne0\). Rational velocities must instead satisfy \(x_3=x_4\), \(x_1=x_2\) and \(x_5=0\). Thus even one row equation distinguishes the coefficient fields. Imposing all the equations gives four real dimensions and just one rational dimension. Here is the general definition and an exact way to check this count.

A \emph{complex Hadamard matrix} of order \(n\) has unimodular entries and satisfies \(HH^*=nI\). Write \(BH(n,k)\) if its entries lie in \(\mu_k\), the group of \(k\)th roots of unity, and put \(\zeta_k=e^{2\pi i/k}\). For a real array \(X\), differentiate orthogonality along \(H_{aj}\exp(itX_{aj})\) at \(t=0\). The resulting \emph{phase tangent} and its two \emph{full defects} are
\begin{align}
 T_H&=\left\{X\in M_n(\R):\ \sum_j H_{aj}\overline{H_{bj}}(X_{aj}-X_{bj})=0\quad(a\ne b)\right\},\label{eq:tangent}\\
 d_{\R}(H)&=\dim_{\R}T_H,\qquad
 d_{\Q}(H)=\dim_{\Q}\bigl(T_H\cap M_n(\Q)\bigr).\label{eq:dimensions}
\end{align}
The second number is not the dimension obtained by viewing the entire real tangent as a rational space. It counts directions defined over \(\Q\), and equals the real dimension of their real span. Neither number is a claim about the dimension of a family of matrices.

Row and column phases give \(X_{aj}=u_a+v_j\), a rationally defined subspace of dimension \(2n-1\). Subtracting \(X_{a0}+X_{0j}-X_{00}\) from \(X_{aj}\) makes the first row and column zero. Thus the two \emph{dephased defects} \(d'_{\R},d'_{\Q}\) are obtained by subtracting \(2n-1\) from the respective full defects. For~\eqref{eq:six} split each complex equation for \(a<b\) into its real and imaginary parts. On the 25 remaining entries this is a \(30\times25\) matrix \(A+\sqrt2 B\) with \(A,B\) rational. The two rational matrices
\[
 \begin{pmatrix}A&2B\\ B&A\end{pmatrix},
 \qquad \begin{pmatrix}A\\B\end{pmatrix}
\]
have ranks 42 and 24. The first represents the map over \(\Q(\sqrt2)\) in the basis \(1,\sqrt2\). Restricting scalars to \(\Q\) doubles the rank, whereas extending to \(\R\) preserves it. Thus the real rank is \(42/2=21\). The second matrix imposes both coefficient equations on a single rational array. The full kernel admits a solution with third-row velocities \((0,-1,0,\sqrt2,-1)\). The ranks give \((d'_{\R},d'_{\Q})=(4,1)\), or \((d_{\R},d_{\Q})=(15,12)\). The full \emph{rational share} \(d_{\Q}(H)/d_{\R}(H)\) is \(4/5\). The dephased share \(d'_{\Q}(H)/d'_{\R}(H)\) is \(1/4\).

The \emph{exact level} of a Butson matrix is the least \(k\) for which row and column phases can put it in \(BH(n,k)\). The four-entry quotients
\[
 H_{aj}H_{b\ell}\overline{H_{a\ell}H_{bj}}
\]
are invariant under these phases. Conversely, after making the first row and column all ones, every entry itself is such a quotient. The exact level is therefore the order of the group generated by the quotients. The primitive entry in~\eqref{eq:six} proves that its exact level is eight.

A \emph{straight phase curve} has the form \(H_{aj}e^{itX_{aj}}\) with fixed \(X\) and orthogonality preserved on a nondegenerate interval. A tangent vector need satisfy only the differentiated equations.

\begin{maintheorem}\label{thm:fixed-level-relative-defect}
Fix a positive integer \(k\) and let the order of the matrix vary. Among matrices \(H\) of exact Butson level \(k\),
\[
 \inf_H\frac{d_{\Q}(H)}{d_{\R}(H)}
 =\begin{cases}
 1,& k=1,2,3,4,6,\\
 0,& \text{otherwise}.
 \end{cases}
\]
For \(k\ge2\) the same formula holds for \(d'_{\Q}/d'_{\R}\), with the infimum taken over matrices with \(d'_{\R}>0\). This domain is empty at level one. At every level outside the five listed, the real span of the velocities of straight phase curves can also have arbitrarily small dimension relative to \(T_H\).
\end{maintheorem}

Sections~\ref{sec:index} and~\ref{sec:classification} prove the theorem using the two seed calculations from Section~\ref{sec:six}. The full ratio never attains zero, since the row and column phases survive at every order. Theorem~\ref{thm:fixed-level-relative-defect} produces a sequence of matrices with the same least alphabet.

Banica proved equality for Fourier matrices and for the alphabets \(2,3,4,6\), and conjectured it for all Butson matrices~\cite[Conjecture~2.9, Proposition~2.10 and Corollary~3.11]{BanicaDefect}. See also Banica~\cite[Conjecture~8.6]{BanicaInvitation}. McNulty and Weigert computed the dephased real defect \(8\) of their order-ten matrix \(S'_{10}\)~\cite[p.~12, (28)]{McNultyWeigert}. Banica and Codex showed that its dephased rational defect is \(0\)~\cite[Proposition~2.9 and Theorems~4.1 and~4.5]{BanicaMW}. Their four-chirp representative has exact level ten. Its entries are signed fifth roots, its four block origins give quotient \(-1\), and the first two rows and columns within the first chirp give a primitive fifth root. Thus the dephased ratio can attain zero at level ten. Reintroducing the row and column phases adds 19 to both dimensions, giving a full share of \(19/27\). A single example therefore leaves open how small the full share can be at that level.

The proof counts two kinds of invariants. One unitary operator detects the real phase tangent and its Galois conjugates together detect the rational tangent. Paired tensor powers turn both dimensions into moments of the same trace function on two compact groups. Different Lie group dimensions force a power-law separation. For finite groups the limiting ratio can be positive for each seed but arbitrarily small as the seed varies. We use both mechanisms to cover all levels. At level five the finite groups require seeds of increasing order. Section~\ref{sec:five} shows that a single seed of order ten suffices by the first mechanism. Section~\ref{sec:six} returns to the order-six examples, their tensor powers and their local deformations. Section~\ref{sec:gap} constructs families where the absolute gap is a fixed fraction of the square of the order. That condition alone does not force the rational share to vanish.

\section{From row equations to group invariants}\label{sec:index}
The row equations are linear in \(X\) but they involve algebraic coefficients. We keep the coefficients in a single operator and let the Galois group change them. On the \(D=n^2\) phase coordinates put
\begin{equation}\label{eq:berezin}
 B(H)_{ij,k\ell}=\frac1n H_{i\ell}\overline{H_{k\ell}}H_{kj}\overline{H_{ij}} .
\end{equation}
This is the Berezin operator of Karabegov~\cite[Section~2, Lemma~4.1 and Theorem~5.1]{Karabegov}. For its relation to the defect see also Tadej~\cite[Theorem~3.2]{TadejTensor}. The map \(X\mapsto ((X\circ H)H^*)/\sqrt n\) preserves the Hilbert--Schmidt norm, where \(\circ\) means entrywise product. Transporting the matrix adjoint \(A\mapsto A^*\) through this isometry gives the antiunitary involution \(X\mapsto B(H)\overline X\). Hence the complex-linear operator \(B=B(H)\) is unitary with \(\overline B=B^{-1}\), so it is symmetric. For real \(X\), equation~\eqref{eq:tangent} says precisely that \((X\circ H)H^*\) is Hermitian, or \(BX=X\). For complex \(X\), \(BX=X\) implies \(B^{-1}\overline X=\overline X\), so both real and imaginary parts are fixed by \(B\). Its complex fixed space therefore has dimension \(d_\R(H)\).

Suppose \(H\in BH(n,k)\), let \(U_k=(\Z/k\Z)^\times\), and write \(B_u=B(H^{[u]})\) for the operator of the entrywise \(u\)th power. A rational array fixed by \(B_1\) is fixed by every \(B_u\). Conversely, expand \(B_1-I\) in any rational basis of \(\Q(\zeta_k)\). Stacking the rational coefficient matrices gives the same complex kernel as stacking the conjugate matrices \(B_u-I\): the change of rows is the nonsingular matrix of field embeddings (with a copy for each equation). This rational kernel has dimension \(d_\Q(H)\). Consequently, with closure in the unitary group on the phase coordinates,
\begin{equation}\label{eq:two-groups}
 C=\overline{\langle B_1\rangle},\qquad G=\overline{\langle B_u:u\in U_k\rangle},\qquad
 d_\R(H)=\dim_{\C}\operatorname{Fix}C,\quad d_\Q(H)=\dim_{\C}\operatorname{Fix}G.
\end{equation}
Every operator fixes the row and column phase space, which we call the \emph{gauge}. In particular each fixes the all-ones phase array. Formula~\eqref{eq:berezin} respects tensor products after regrouping the indices~\cite[Lemma~3.12(c)]{TadejTensor}. In a tensor power one Galois automorphism acts on \emph{every} factor, so the group acts diagonally.

For the Fourier calculation~\cite[Example~1, (7)]{Karabegov}, the vectors \(X_{ij}=\zeta_k^{ai+bj}\) diagonalize \(B(F_k)\), where \(F_k=(\zeta_k^{ij})_{i,j\in\Z/k\Z}\). In~\eqref{eq:berezin} the inner index sum forces \(\ell=j+a\), so the eigenvalue is \(\zeta_k^{ab}\). The eigenvalue for \(B_u(F_k)\) is \(\zeta_k^{ab/u}\). Thus \(C=G\) is cyclic of order \(k\) for this matrix. This will let us raise the exact level without losing a dimension difference.

\begin{theorem}[Tensor index law]\label{thm:butson-index}
Let \(H\in BH(n,k)\), \(n\ge2\), let \(C,G\) be as in~\eqref{eq:two-groups}, and put \(K=H\otimes\overline H\). For \(K^{\otimes r}\) the ratio of the full rational and real defects tends to \(1/[G:C]\), interpreted as zero for infinite index. The same holds after dephasing, for which the denominator is positive for all sufficiently large \(r\). If \(\dim G>\dim C\), both ratios are asymptotic to \(b r^{-(\dim G-\dim C)/2}\) for the same \(b>0\). The two defects agree at every paired power if and only if \(G=C\). The conclusions hold for ordinary powers \(H^{\otimes r}\) as well if the determinant image of \(G\) is finite.
\end{theorem}
The constant \(b\) is common to the full and dephased ratios within a given tower. It may differ between paired and ordinary powers.
\begin{proof}
Haar averaging projects any unitary representation onto its fixed space. On \(H\otimes\overline H\) the phase action is \(g\otimes\bar g\); its trace is \(|\tr g|^2\). It follows that the full defects are
\[
 I_L(r)=\int_L|\tr g|^{2r}\,dg,\qquad L=C,\ G,
\]
with Haar probability measure on each group. A unitary in dimension \(D\) has trace of modulus \(D\) only when it is scalar, and here a scalar fixing the all-ones vector is the identity. Away from any neighborhood of that element the normalized trace modulus is uniformly less than one.

The index limit itself has a short proof without a local expansion. Write \(f(g)=|\tr g|^2/D^2\) and \(a_r=\int_C f^r\). Since \(f(1)=1\), a neighborhood of the identity shows \(a_r^{1/r}\to1\). For each \(g\) the normalized coset integral
\[
 K_r(g)=a_r^{-1}\int_C f(gc)^r\,dc
\]
is one on \(C\) and tends to zero off \(C\), since a compact coset missing the identity has maximum strictly less than one. The integrand gives \(K_r(g)\ge0\). For the upper bound \(K_r(g)\le1\), in the paired tensor representation \(\rho_r\) it is \(\tr(\rho_r(g)P_C)/\operatorname{rank}P_C\), where \(P_C\) is the Haar projection. The trace is a sum of \(\operatorname{rank}P_C\) diagonal coefficients of a unitary, each of modulus at most one. Integrating over \(G\) and using dominated convergence gives \(I_G(r)/I_C(r)\to\operatorname{Haar}_G(C)=1/[G:C]\). The same neighborhood argument gives \(I_L(r)^{1/r}\to D^2\) for either group; in particular the gauge has smaller exponential order. For the rate we now measure how quickly the trace drops from its maximum.

Write \(g=\exp X\) near the identity. For skew-Hermitian \(X\),
\[
 |\tr\exp X|^2=D^2-D\|X\|_{\rm HS}^2+|\tr X|^2+O(\|X\|^3).
\]
The Lie algebra kills a fixed unit vector, so \(|\tr X|^2\le(D-1)\|X\|_{\rm HS}^2\). Thus the loss from the maximum is a positive definite quadratic form to leading order. In local coordinates set \(X=Y/\sqrt r\). Smooth positive Haar density at zero gives a positive Gaussian limit; the quadratic lower bound dominates the integrand by \(\exp(-c\|Y\|^2)\) in a fixed small chart. The complement contributes exponentially less. Hence \(I_L(r)\sim a_L D^{2r}r^{-\dim L/2}\) for \(a_L>0\); for a finite group use its mass at the identity.

If the dimensions agree, \(C\) is open in \(G\); Haar measure on \(G\) restricts to \(1/[G:C]\) times Haar measure on \(C\). The other cosets avoid the unique maximum. If the dimensions differ, divide the two Gaussian equivalents. Subtracting the gauge \(2n^{2r}-1\) cannot change either equivalent. Equality for all powers forces limiting ratio one; the converse follows from~\eqref{eq:two-groups}.

For ordinary powers the integrand is \((\tr g)^r\). It is generally complex. The finite determinant hypothesis gives \(\tr X=0\) on the Lie algebra. Thus \(\tr\exp X=D-\|X\|_{\rm HS}^2/2+O(\|X\|^3)\). After the same rescaling the cubic phase vanishes and the absolute values have Gaussian domination. In this case \(I_L(r)\sim a'_L D^r r^{-\dim L/2}\) with \(a'_L>0\), and the gauge is \(2n^r-1\). If the dimensions agree, the normalized Haar measures near the identity differ by the factor \(1/[G:C]\), so \(a'_G/a'_C=1/[G:C]\). If they differ, the ratio tends to zero by the two powers of \(r\).
\end{proof}

To pass to a multiple \(k\) of a seed level \(m\), tensor the seed with \(F_k\). Its primitive Fourier quotient gives exact level \(k\). The map of unit groups \(U_k\to U_m\) is onto. The new joint group lies in the tensor action of \(G\times\langle B(F_k)\rangle\), and restriction to the tensor product with the constant Fourier vector gives a surjection onto \(G\), with finite kernel. The same applies to \(C\). Indeed the tensor action is faithful on this product: if \(g\otimes L=I\) then both factors are scalar, hence identities since both fix a nonzero vector. In particular inflation preserves both Lie dimensions, and finite determinant image when present.

\section{Proof of the fixed-level classification}\label{sec:classification}

We first dispose of the equality cases. The real and imaginary parts of~\eqref{eq:tangent} at level two or four are rational equations. At levels three and six the real parts of the coefficients are rational and their imaginary parts are rational multiples of \(\sqrt3\). Dividing that part by \(\sqrt3\) gives rational equations again. Level one has only the order-one matrix. To see that the dephased ratio is nonempty at each \(k\ge2\) in the equality branch, use \(F_k\otimes F_k\). For \(s,a,t,j\in\Z/k\Z\) put \(H_{(s,a),(t,j)}=\zeta_k^{st+aj}e^{i\theta_{sj}}\), where \(\theta_{s0}=\theta_{0j}=0\). For different outer rows sum over \(t\); for equal outer rows the phases cancel and one sums over \(j\). Varying \(\theta_{11}\) gives a nonzero dephased velocity at the exact-level-\(k\) matrix with \(\theta=0\).

\subsection{Circles at levels eight and twelve}
Use the matrix \(H\) of~\eqref{eq:six} for \(m=8\). For \(m=12\), let \(H_{aj}=\zeta_{12}^{E_{aj}}\) with
\begin{equation}\label{eq:twelve}
 E=\begin{pmatrix}
 0&0&0&0&0&0\\0&0&3&6&6&9\\0&3&9&4&10&6\\
 0&6&7&1&4&10\\0&6&1&10&7&4\\0&9&6&7&1&3
 \end{pmatrix}.
\end{equation}
Both matrices are specializations of the order-six Di\c{t}\u{a} family up to equivalence~\cite[Example~2 and Theorem~11]{MatszangoszSzollosi}. Section~\ref{sec:six} gives the parameters and permutations. Each is dephased with a primitive entry. Summing the six entry quotients for each pair of distinct rows gives zero.

Here is how the two seeds enter the classification. Propositions~\ref{prop:eight-self-tensor} and~\ref{prop:twelve-berezin}, proved independently in Section~\ref{sec:six}, give
\[
\begin{array}{c|cc|c}
m&\dim C&\dim G& d_\Q(H^{\otimes r})/d_\R(H^{\otimes r})\\ \hline
8&1&6&O(r^{-5/2})\\
12&1&\ge 15&O(r^{-7})
\end{array}
\]
In both cases the determinant image is finite. Thus Theorem~\ref{thm:butson-index} also gives vanishing share for the paired powers. For a multiple \(q\) of \(m\), adjoining the Fourier factor \(F_q\) preserves both dimensions by the finite-kernel argument following that theorem. Its determinant contribution has finite order. Taking powers of the resulting seed gives both shares tending to zero at exact level \(q\), with or without dephasing.

\subsection{Finite permutation groups with a large alternating section}
For the remaining levels the seed itself will vary. Write \(R=\Z/m\Z\), \(V=R^h\), \(q=m^h\), and let \(\pi\) be any permutation of \(V\) fixing zero. Take \(\pi_0=\pi\) and \(\pi_s=\mathrm{id}\) otherwise. With \(s,t\in R\) and \(a,j\in V\), use the dot product \(\langle a,b\rangle=\sum_{i=1}^h a_i b_i\) in \(R\) and put
\begin{equation}\label{eq:block}
 H_{(s,a),(t,j)}=\zeta_m^{st+\langle a,\pi_s(j)\rangle}.
\end{equation}
For unequal \(s\) the outer character sum over \(t\) vanishes; for equal \(s\) and unequal \(a\) the inner character sum over \(j\) vanishes. The entry \(s=t=1,\ a=j=0\) in this dephased matrix proves exact level \(m\).

\begin{proposition}[A finite group mechanism]\label{prop:alternating-berezin}
Suppose a unit \(u\) modulo \(m\) satisfies
\(\gcd(u-1,m)<\sqrt m\) and \(\gcd(u^2-1,m)<m\).
At exact level \(m\) and every multiple, there are matrices with \(d_\Q/d_\R\) tending to zero for which both phase groups are finite. In particular this holds for every prime \(m\ge5\) and for \(m=9\).
\end{proposition}
\begin{proof}
Fourier transform the phase indices \(a,t\) with the character of exponent \(\delta t-\langle a,x\rangle\). For \(v\in U_m\), the transformed operator acts by pullback, \(\widehat{B_v X}(p)=\widehat X(\phi_v(p))\), with coordinate permutation
\begin{align}
 \phi_v\colon(s,\delta,y,x)&\longmapsto (r,\delta,j,z),&
 r&=s-v^{-1}\delta,\notag\\
 j&=\pi_s^{-1}(\pi_s(y)+v^{-1}x),&
 z&=v(\pi_r(j)-\pi_r(y)).\label{eq:fibre-map}
\end{align}
Indeed the exponent of the entry of \(B_v\) connecting \(((s,a),(t,y))\) and \(((r,b),(\ell,j))\) is
\(v(s-\nobreak r)(\ell-\nobreak t)+v\langle a,\pi_s(j)-\nobreak\pi_s(y)\rangle+v\langle b,\pi_r(y)-\nobreak\pi_r(j)\rangle\).
The two Fourier sums give respectively \(r,j\), leaving frequency \(z\). In particular all group elements act as permutations on \(D=(mq)^2\) letters in one basis.

Put \(\delta=1\). Equation~\eqref{eq:fibre-map} preserves \(c=y+sx\), as is seen separately when the step starts at zero, ends at zero, or avoids zero. For \(c=0,\ x\ne0\), call the slice with \(s=0\) the base fibre and write \(A=\{a_v:x\mapsto vx,\ v\in U_m\}\) and \(g(x)=-\pi(-x)\). A step enters \(s=0\) from \(s=v^{-1}\) and acts on \(x\) there by \(a_vga_v^{-1}\); away from \(s=0\) it leaves \(x\) unchanged. A sequence of steps returning to \(s=0\) thus permutes the nonzero \(x\)'s in the base fibre. Starting at zero, apply \(\phi_{-1}\) exactly \(b\) times, where \(1\le b<m\) represents \(v^{-1}\), and finish with \(\phi_v\). The first step gives \(z=-\pi^{-1}(-x)=g^{-1}(x)\). The last returns to zero, giving the fibre permutation
\[
 w_a=a(ga g^{-1})^{-1},\qquad a=a_v .
\]
To see the return map at work, take \(m=5,\ h=1,\ v=2\) and \(\pi=(3\ 4)\). Then \(g=(1\ 2)\) and \(a_v=(1\ 2\ 4\ 3)\). The base position moves along \(0,1,2,3,0\) and the fibre returns by \((1\ 4\ 2)\). The argument below keeps \(m\) fixed and lets \(h\) grow.

Let \(M=\langle w_a:a\in A\rangle\), \(\Gamma=\langle A,gAg^{-1}\rangle\). The identities
\(aw_ba^{-1}=w_{ab}w_a^{-1}\) and \(ga g^{-1}=w_a^{-1}a\) give normality of \(M\) in \(\Gamma\). Indeed \(A\) normalizes \(M\), and \(A\) and \(M\) together generate \(\Gamma\). Thus the quotient is an image of the abelian group \(A\).

The permutation \(x\mapsto ux\) on \(q-1\) nonzero vectors has \(\gcd(u-1,m)^h-1\) fixed points and \((\gcd(u^2-1,m)^h-\gcd(u-1,m)^h)/2\) two-cycles. These counts are \(o(\sqrt{q-1})\) and \(o(q-1)\). By the same-class criterion of Eberhard and Garzoni~\cite[Corollary~1.2(1)]{EberhardGarzoni}, this permutation and a uniformly random conjugate generate a group containing the alternating group \(A_{q-1}\) with probability tending to one. Indeed, simultaneous random conjugation of the pair gives two independent uniform elements of the same class without changing the generation probability. A uniform zero-fixing \(\pi\) makes \(g\) uniform on the nonzero vectors. For large \(h\) choose such a \(g\). Then \(\Gamma\) contains \(A_{q-1}\) and so does \(M\), since \(A_{q-1}\) is perfect. The coordinate permutation group is anti-isomorphic to \(G\) by pullback. The stabilizer of the base fibre induces a permutation group there containing \(M\). It follows that \(|G|\ge(q-1)!/2\); we do not identify the whole group with \(A_{q-1}\).

By contrast \(\log|C|=O(\sqrt{D\log D})=O_m(q\sqrt{\log q})\). Indeed, assign each maximal prime power dividing the order of a permutation to a cycle contributing it. The powers assigned to one cycle are pairwise coprime, so their product divides its length. Their sum is at most their product, giving total sum at most \(D\). Those at most \(y\) contribute \(O(y)\) to the log order by the Chebyshev bound for \(\operatorname{lcm}(1,\dots,\lfloor y\rfloor)\); the others contribute at most \(D\log D/y\). Take \(y=\sqrt{D\log D}\). Thus \(|C|/|G|\to0\) as \(h\to\infty\). For each fixed seed, Burnside's formula on \(r\)-tuples gives the full defect ratio for ordinary tensor powers tending to \(|C|/|G|\) as \(r\to\infty\), since only the identity fixes all \(D\) letters. By Theorem~\ref{thm:butson-index} the dephased ratio has the same positive limit, since finite groups have finite determinant image. Choosing \(h\) first and \(r\) second gives zero infimum for both ratios. For \(m\mid k\), inflation by \(F_k\) increases \(|C|\) by at most the fixed factor \(k\), while \(|G|\) does not decrease, by the projection argument following Theorem~\ref{thm:butson-index}. For the two particular cases take \(u=2\). The two gcds are \(1,1\) for primes \(m\ge5\) and \(1,3\) for \(m=9\).
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:fixed-level-relative-defect}]
Every positive integer outside \(\{1,2,3,4,6\}\) is divisible by a prime at least five, by \(9\), by \(8\), or by \(12\). The two small seeds and Proposition~\ref{prop:alternating-berezin} therefore cover all remaining levels. To see the assertion about straight velocities, let \(H_{aj}e^{itX_{aj}}\) remain Hadamard on a nondegenerate interval. For a row pair \(a,b\), group the columns by the value of \(X_{aj}-X_{bj}\). Distinct exponential functions of \(t\) are linearly independent, so the coefficient sum in every group is zero~\cite[Proposition~1.9(4)]{BanicaDefect}. As in the proof of~\cite[Theorem~4.5]{BanicaMW}, imposing the same frequency equalities on \(Y\) gives homogeneous rational equations. Their solution space contains \(X\), and every vector in it still gives cancellations, even if groups merge. It is a rational subspace of \(T_H\), so \(X\) belongs to the real span of rational tangents. The span of all these velocities therefore has dimension at most \(d_\Q(H)\).
\end{proof}

\section{One fifth-root matrix suffices}\label{sec:five}
The seeds in Proposition~\ref{prop:alternating-berezin} retain a positive rational share. Powers of the level-five matrix \(H=\sqrt{10}\,S_{10}\) drive this share to zero. McNulty and Weigert give this matrix and report its isolation~\cite[Equation~(26) and the discussion following Proposition~2]{McNultyWeigert}. It differs from the four-chirp example of~\cite{BanicaMW}. Its fifth-root exponent rows are listed down the left column, then down the right.
\[
\begin{array}{ll}
\mathtt{0000000000}&\mathtt{0322301441}\\
\mathtt{0123440123}&\mathtt{0204432311}\\
\mathtt{0241313024}&\mathtt{0131024342}\\
\mathtt{0314214203}&\mathtt{0013122434}\\
\mathtt{0432143210}&\mathtt{0440231132}.
\end{array}
\]
Proposition~\ref{prop:fifth-isolated-square} compares the isolated seed with its square. Theorem~\ref{thm:fifth-tensor-ratio} treats higher powers and Corollary~\ref{cor:fifth-fourier-inflation} covers all levels divisible by five.

\begin{proposition}[The square of the isolated seed]\label{prop:fifth-isolated-square}
The ordered pairs \((d'_\R,d'_\Q)\) for \(H\) and its ordinary tensor square \(H\otimes H\) are respectively \((0,0)\) and \((419,259)\). Both matrices have exact level five; the square has order 100.
\end{proposition}
\begin{proof}
Each quotient of two different rows contains each fifth root twice, and the tensor square retains a primitive entry in a dephased row. Write \(z=\zeta_5\). For the square we may use \(H\otimes\overline H\), since multiplying the within-half indices of both axes by two negates all the exponents of \(H\) modulo five. Under the identification of \(\C^{100}\otimes\overline{\C^{100}}\) with endomorphisms, \(B_u\otimes\overline{B_u}\) acts by conjugation. Thus we need the commutant of \(B_1\) and the common commutant. It suffices in the latter case to use \(B_1,B_3\), since \(B_{-u}=B_u^{-1}\).

Here is a small-block calculation of both dimensions. Index each half by \(\mathbb F_5\) from zero. A cell has two half labels \(A=(a,b)\) and a position \(x=(s,t)\) in the plane. Its row and column indices within their halves are
\[
 r_0(x)=s,\quad r_1(x)=t-s,\qquad c_0(x)=t,\quad c_1(x)=2s+t.
\]
For each \(A\) the pair \((r_a,c_b)\) is invertible. Let \(e(A,x;D,y)\) denote the exponent of \(10B_1\) in these coordinates. Substituting the four quadratics
\(st,st-s^2,3t^2-st,3s^2+t^2+3st\)
for the four blocks of \(H\) gives \(e(A,x;D,y)=e(A,0;D,y-x)\). The Fourier mode \(z^{-\nu\cdot x}\) therefore has matrix
\[
 L_u(\nu)_{AD}=\frac1{10}\sum_{y\in\mathbb F_5^2}
                 z^{u e(A,0;D,y)-\nu\cdot y}.
\]
The nullities of \(L_1(\nu)-I\) sum to 19. These are precisely the row and column gauges. Hence the seed has no dephased real or rational tangent.

For each ordered pair \(\nu,\mu\), give a \(4\times4\) matrix \(T\) sixteen unknown entries. The following sums of nullities can be reproduced by row reduction over \(\Q[z]/(1+z+\cdots+z^4)\). For each indicated \(u\) stack the sixteen scalar equations \(L_u(\nu)T-TL_u(\mu)=0\), and add \(16\) minus the number of pivots over the \(25^2\) pairs.
\[
\begin{array}{c|ccc}
 u & \text{on the gauge} &\text{on its complement}&\text{total}\\ \hline
 1 &19^2&257&618\\
 1,3&19^2&97&458
\end{array}
\]
There are no cross terms since both maps preserve the gauge and its orthogonal complement and \(B_1\) has no further fixed vector. The supplement certifies the dimensions by parametrizing the commuting maps in these coordinates. On the common complement it gives 97 free parameters for the joint system. Subtracting \(2\cdot100-1\) for the gauge of the square gives the asserted pair.
\end{proof}

In the next two results the tensor height \(r\) is a positive integer. The Fourier order \(q\) in the corollary is also positive.
\begin{theorem}[A tower at level five]\label{thm:fifth-tensor-ratio}
For \(N=10^r\), the dephased real and rational defects of \(H^{\otimes r}\) are asymptotic to positive constants times \(N^2 r^{-c/2}\) and \(N^2r^{-g/2}\), respectively, where \(c=\dim C\), \(g=\dim G\), \(1\le c\le6\) and \(g-c\ge2\). In particular the rational share is \(O(1/\log N)\), the gap is \(\Omega(N^2/(\log N)^3)\), and every matrix has exact level five.
\end{theorem}
\begin{proof}
Use the blocks \(L_u(\nu)\) from Proposition~\ref{prop:fifth-isolated-square}. We will show that \(C^\circ\) has dimension four and \(G^\circ\) is nonabelian. The first step is to find all multiplicative relations up to torsion in the spectrum of \(B_1\).

For \(t=z,z^2,z^3,z^4\), write
\[
 f_t(x)=x^3-\tfrac12(t+t^2)(x^2+x)+t^3,\qquad
 D(t)=\begin{pmatrix}0&t^3&-t\\2t^3&t&t^4\\-2t&t^4&t^2\end{pmatrix}.
\]
The characteristic polynomial of \(D(t)/2\) is \(f_t\). Put \(A=B_1^{10}\). The following polynomial identity records the calculation on all 25 modes:
\[
 \prod_{\nu}\det(xI-L_1(\nu)^{10})
 =(x-1)^{28}\prod_{a=1}^4
 \det\bigl(xI-(D(z^a)/2)^{10}\bigr)^6.
\]
It can be checked by forming the powers by squaring, expanding determinants of order at most four and reducing \(z^4=-1-z-z^2-z^3\) after each multiplication. The two triples at \(t=z,z^2\) and their complex conjugates thus parameterize the spectrum. The product of each triple is \(-t^3\).

Both cubics are irreducible over \(K=\Q(z)\). Indeed \(8f_z(x/2)\) reduces at \(z=3\bmod11\) to \(x^3-x^2-2x-4\), which has no root in \(\mathbb F_{11}\). A root in \(K\) would be integral and hence reduce there. Apply the automorphism \(z\mapsto z^2\) for the other cubic. With \(\Delta_t\) the discriminant of \(f_t\), expansion gives
\[
 16^2\Delta_z\Delta_{z^2}=104945\,(z^3(z^2)^3)^2.
\]
The product is not a square in \(K\), whose only quadratic subfield is \(\Q(\sqrt5)\). Neither \(104945\) nor \(104945/5\) is a rational square.

The joint Galois group acts transitively on each triple. It has an element with opposite permutation signs on them, since the product of the two Vandermonde determinants is not fixed. Its cube is a transposition in one factor and trivial in the other. Conjugating by the transitive action gives the entire first symmetric group supported on that factor. Removing its component from a lift of a three-cycle on the other gives independent three-cycles on the two triples.

For each triple the only rational exponent vectors giving a torsion relation after clearing denominators are the constant vectors. Indeed the relation space contains the constants and is invariant under a three-cycle. The remaining two-dimensional rational representation is irreducible. If all vectors gave relations, the trace \((t+t^2)/2\) would be integral. This is impossible since \(t+t^2\) is a unit. For a relation involving both triples, subtract its translate by one of the independent three-cycles. This gives a relation supported on just that triple, with coefficient sum zero. Hence the difference vanishes. The exponents must be constant on each triple.

It follows by the character criterion for density in a torus that the powers of \(A\) are dense in the product of the two tori of triples with product one, acting by inverse phases on their conjugates. In particular \(A\in C^\circ\) and \(c=4\). The determinant of \(B_1\) has finite order by the spectral formula, and so do its Galois conjugates.

To see that \(G^\circ\) is nonabelian, compare \(A\) with \(B_2AB_2^{-1}\) inside it. On the mode \(\nu=(1,0)\) the subspace with coordinates \((x,-x,y,w)\), in half-label order \(00,01,10,11\), is invariant. In coordinates \((x,y,w)\) the matrices of \(B_1,B_2,B_2^{-1}\) are respectively \(D(z),D(z^3),D(z^2)\) divided by two. For \(T=D(z)^{10}\), the first diagonal entry of
\[
        [T,D(z^3)T D(z^2)]
\]
is \(7\bmod11\) at \(z=3\), by direct multiplication. Restoring the invertible factor \(2^{-22}\) preserves nonvanishing. A nonabelian compact connected Lie group has dimension at least two more than its rank, from a pair of opposite roots. Since it contains \(C^\circ\), we obtain \(g\ge c+2\). Theorem~\ref{thm:butson-index} now gives the stated estimates. A primitive entry persists in every dephased tensor power.
\end{proof}

\begin{corollary}[Multiples of five]\label{cor:fifth-fourier-inflation}
For each fixed multiple \(q\) of five, the ordinary powers \((H\otimes F_q)^{\otimes r}\) have exact level \(q\). The decay exponent of their rational share remains \((g-c)/2\); their leading constant is \(b_H/m_q\), where \(b_H\) is the seed's leading constant and \(m_q\) is a positive divisor of \(q\).
\end{corollary}
\begin{proof}
Apply the identity-chart calculation of Theorem~\ref{thm:butson-index} to the tower of Theorem~\ref{thm:fifth-tensor-ratio}. The projections of the inflated groups onto \(G,C\) have finite kernels of orders \(k_G,k_C\) in the cyclic Fourier factor of order \(q\). On their identity charts the trace has acquired a factor \(q^2\), and normalized Haar mass is divided by the covering degree. Thus the leading real and rational moments acquire the respective factors \(q^{2r}/k_C\) and \(q^{2r}/k_G\). The kernel for \(C\) is contained in the kernel for \(G\), so \(m_q=k_G/k_C\) divides \(q\). Subtracting the gauge again leaves the leading ratio unchanged.
\end{proof}

\section{The defects and tensor powers of two order-six matrices}\label{sec:six}
Proposition~\ref{prop:dita} follows the opening example through its one-parameter family. Proposition~\ref{prop:eight-quadratic} gives a quadratic gap with a real tensor partner. Propositions~\ref{prop:eight-self-tensor} and~\ref{prop:twelve-berezin} give rates of decay for the rational share in the two towers.

\subsection{The phase parameter in order six}
We use Di\c{t}\u{a}'s family~\cite{Dita} in the parametrization of Matszangosz and Sz\"{o}ll\H{o}si~\cite[Example~2, (10)]{MatszangoszSzollosi},
\[
 D_6(c)=\begin{pmatrix}
 1&1&1&1&1&1\\
 1&-1&i&-i&-ic&ic\\
 1&i&-1&i&-i&-i\\
 1&-i&i&-1&ic&-ic\\
 1&-i\bar c&-i&i\bar c&-1&i\\
 1&i\bar c&-i&-i\bar c&i&-1
 \end{pmatrix},\qquad |c|=1.
\]
To recover~\eqref{eq:six}, take \(c=\zeta_8^3\), read the rows in order \(021453\) and the columns in order \(132540\), then dephase. For~\eqref{eq:twelve} use \(c=\zeta_{12}\) and the orders \(021543\) and \(132450\). Here and below the lists give the original indices, starting at zero. Permutations and dephasing preserve the velocity equations up to a permutation of coordinates.

Bengtsson et al.~\cite[pp.~25--27, (71)]{Bengtsson} computed the real defect \(4\) at the Di\c{t}\u{a} point \(z=1\) in their parametrization. We show that this value holds throughout the family and compute the rational defect at every root of unity.

\begin{proposition}[The Di\c{t}\u{a} family]\label{prop:dita}
For every \(|c|=1\), \(d'_\R(D_6(c))=4\). If \(c\) is a root of unity then \(d'_\Q(D_6(c))=4\) for \(c^4=1\) and \(d'_\Q(D_6(c))=1\) otherwise.
\end{proposition}
\begin{proof}
Write \(u=\Re c,\ v=\Im c\). Split the 15 row-pair equations into real and imaginary parts on the 25 dephased variables. In each column the powers of \(c\) are either \(0,1\) or \(0,-1\), possibly just \(0\). Thus each row ratio is \(i^a c^b\) with \(b=0,\pm1\), and the system is an integral pencil \(M_0+uM_1+vM_2\). On putting \((u,v)=(1-t^2,2t)/(1+t^2)\) and clearing the denominator we obtain
\[
 (1+t^2)M_0+(1-t^2)M_1+2tM_2 .
\]
To see four independent velocities, index the rows and columns from zero. For signs \(\epsilon,\eta\) write \(a=a_\epsilon=2-\epsilon\) and \(b=b_\eta=(9-\eta)/2\). Given real \(z_0,z_1,z_2,z_3\), take a skew matrix \(K\) and a symmetric matrix \(S\) with the following entries. Symmetry and skew symmetry determine the reversed entries. All unlisted entries vanish.
\[
\begin{aligned}
 K_{a2}&=2(uz_3+\epsilon z_1), & K_{b2}&=2(uz_3-\eta z_2),\\
 K_{13}&=2(z_1-uz_2), & K_{45}&=-2(z_2+uz_1),\\
 K_{ab}&=z_0+\epsilon z_1+\eta z_2+\epsilon\eta z_3,
   & S_{ab}&=-v(\eta z_1+\epsilon z_2),\\
 S_{0a}&=-v(z_3+\epsilon z_2), & S_{0b}&=-v(z_3+\eta z_1),\\
 S_{2a}&=v(z_3-\epsilon z_2), & S_{2b}&=v(z_3-\eta z_1).
\end{aligned}
\]
With \(X=K+S\), set \(Y_{ij}=X_{ij}-X_{i0}-X_{0j}\). Substitution in~\eqref{eq:tangent} gives zero for each coefficient of \(z_0,z_1,z_2,z_3\) upon using \(u^2+v^2=1\). The skew part of \(Y\) is \(K\). The four entries \(K_{ab}\) recover the four parameters by taking their signed averages with weights \(1,\epsilon,\eta,\epsilon\eta\).

For the opposite bound, number the 30 rows from zero by lexicographic row pair, real part then imaginary part, and the 25 columns in row-major order from zero. The following table specifies two \(21\)-minors by the rows and columns \emph{omitted}.
\[
\begin{array}{ll}
 \text{rows omitted}&\text{columns omitted}\\
 19,21,23,24,25,26,27,28,29&17,21,22,23\\
 1,2,5,9,11,21,26,27,29&4,11,19,21 .
\end{array}
\]
Each determinant has degree at most 42. Evaluating at \(0,\ldots,42\), interpolating and taking a monic gcd gives degrees 41 and 42 and gcd \((1+t^2)^{13}\). Thus at least one minor survives at each real \(t\). At \(c=-1\) the second minor of \(M_0-M_1\) is \(-4\). This gives rank at least 21 throughout, so the four velocities span.

For rational \(Y\), both \(K\) and \(S\) are rational, since
\(2S_{ij}=Y_{ij}+Y_{ji}-Y_{ii}-Y_{jj}\). Thus the \(z_j\) are rational. The entries \(K_{a2},K_{13},K_{45}\) give \(uz_j\) for \(j=1,2,3\), and \(S_{0a},S_{0b}\) give \(vz_j\) for the same indices. Unless \(u,v\) are both rational, only \(z_0\) is free. Conversely, if both are rational, all four rational parameters are allowed. For torsion \(c\), rationality of both makes the algebraic integers \(2u,2v\) integers. Since their squares sum to four, this happens exactly when \(c^4=1\).
\end{proof}

Order six is minimal among complex Hadamard matrices with a strict gap, by the classifications in smaller orders. Up to order five the classifications of Craigen~\cite[Theorem~1]{Craigen} and Haagerup~\cite{HaagerupFive} (see the proof by Matolcsi, Ruzsa and Weiner~\cite[Proposition~2.1]{MRW}) leave the prime Fourier matrices, the order-one matrix and the order-four family. Prime Fourier matrices have no dephased defect. In the order-four family every row equation, up to a scalar, is rational or has the form \(L+cM=0\) for real linear forms \(L,M\) with rational coefficients. For nonreal \(c\) this is \(L=M=0\), and for real unit \(c\) it is rational. At order six, eight is the least level admitting a gap. The only lower levels left by Theorem~\ref{thm:fixed-level-relative-defect} are \(p=5,7\), where a vanishing sum of \(p\)th roots must have length divisible by \(p\), by the minimal polynomial of \(\zeta_p\).

Lampio, \"Osterg{\aa}rd and Sz\"{o}ll\H{o}si~\cite[Table~2]{LOS} list 143 monomial classes of \(BH(8,8)\), where independent row and column permutations and multiplication of rows and columns by eighth roots are allowed. We computed both ranks for each representative as in Section~1, now with 49 dephased variables. The gaps \(0,1,2,3,4,5\) occur \(101,19,4,6,10,3\) times, respectively. One class has exact level two and fourteen have exact level four. The other 128 have exact level eight and account for all 42 strict gaps.

\subsection{Tensoring the eighth-root seed with a real matrix}
A real tensor factor lets us separate the angular equations from a second system obtained by changing a difference to a sum. For \(m>1\) both systems contribute to the gap.
\begin{proposition}[An exact quadratic gap]\label{prop:eight-quadratic}
For \(H\) in~\eqref{eq:six} and any real Hadamard matrix \(K\) of order \(m\), \(K\otimes H\) has exact level eight and
\[
 d'_\R=10m^2-7m+1,\qquad d'_\Q=7m^2-7m+1 .
\]
Its defect gap is \(N^2/12\) at order \(N=6m\), in particular for all \(m=2^r\).
\end{proposition}
\begin{proof}
Let \(A_H\) be the radial analogue of \(T_H\): replace the difference in~\eqref{eq:tangent} by a sum and include equal rows. Make the rational, invertible outer change of coordinates
\[
 Z_{ac,ij}=\sum_b K_{ab}K_{cb}X_{ai,bj},\qquad
 X_{ai,bj}=m^{-1}\sum_c K_{ab}K_{cb}Z_{ac,ij}.
\]
The transformed outer blocks \(Z_{aa}\) obey the equations of \(T_H\). For \(a\ne c\), combine the equations on the blocks \(Z_{ac}\) and \(Z_{ca}\) in both orientations. On \((Z_{ac}+Z_{ca})/2\) one obtains \(T_H\), and on \((Z_{ac}-Z_{ca})/2\) one obtains \(A_H\). These systems are independent. We therefore have \(m(m+1)/2\) angular copies and \(m(m-1)/2\) radial copies, also over rational points. Over \(\R\) the same multiplicities follow from Tadej's tensor rule and real orthogonal spectrum~\cite[Lemmas~3.12(c) and~3.15]{TadejTensor}. The seed's full angular dimensions are \(15,12\). The radial ones, by the same rank calculation with a plus sign and the six diagonal equations, are \(5,2\). Subtract the product gauge \(12m-1\). After sign dephasing the first outer block is a copy of \(H\), so the product has exact level eight.
\end{proof}

\subsection{Tensoring the seed with itself}
In ordinary powers, a single operator and its Galois conjugates give different powers of \(r\) in the two defects. We compute the leading constants at level eight.
\begin{proposition}[The eighth-root tower]\label{prop:eight-self-tensor}
For \(H\) in~\eqref{eq:six} and \(N=6^r\),
\[
 d_\R(H^{\otimes r})\sim \frac{\sqrt3 N^2}{4\sqrt{\pi r}},
 \qquad d_\Q(H^{\otimes r})\sim\frac{27N^2}{4\pi r^3}.
\]
The rational share is therefore asymptotic to \(9\sqrt{3/\pi}\,r^{-5/2}\), also after dephasing. The same asymptotic formula for the ratio holds for \(H^{\otimes r}\otimes F_q\) at every fixed exact level \(q\) divisible by eight, with just one Fourier factor.
\end{proposition}
\begin{proof}
Here the full compact groups of~\eqref{eq:two-groups} are
\[
 C=S^1\times C_4,\qquad G=SO(3)\times SO(3)\times C_4.
\]
Put \(U=B_1\) and \(V=B_3\). Their inverses supply the other two twists. We give the finite calculation first, so that the source of each rotation in \(G\) can be checked directly.

There is an orthogonal splitting into spaces of dimensions \(9,9,18\), with projections \(K,L,M\) commuting with \(U,V\). On \(M\) we have \(UV=U^4=I\) and \(U^j\) has trace 10 for \(j=1,2,3\). To describe either nine-space, take the corresponding line of
\[
\begin{array}{c|cc|rr}
 &A&D&c&t\\ \hline
 K& U& V&-2/3&-1/5\\
 L&-U&-V&0&1/3
\end{array}
\]
and put \(h=1-c^2\). The space is the sum of three mutually orthogonal copies of the following frame. In each copy the vectors \(e,f,j\) have Gram matrix and actions
\[
\begin{gathered}
 \begin{pmatrix}1&t&0\\t&1&0\\0&0&h(1-t^2)\end{pmatrix},
 \qquad Ae=e,\quad Df=f,\\
 Af=cf+(1-c)te+j,\qquad De=ce+(1-c)tf-j,\\
 Aj=cj+h(te-f),\qquad Dj=cj+h(e-tf).
\end{gathered}
\]
One can recover the projections from \(U,V\). Project orthogonally onto \(\operatorname{im}(U^4-I)+\operatorname{im}(V^4-I)\) to obtain \(K\). Put \(S=(I-K)\operatorname{im}(UV-I)\), take \(L\) to be the orthogonal projection onto \(S+US\) and set \(M=I-K-L\). On each nine-space let \(R,Q\) project orthogonally onto the fixed spaces of \(A,D\), respectively, extending by zero on the complement. Set \(W=QR/t\) and \(J=AW-cW-(1-c)tR\).

The supplement tabulates \(K,L,M\) and both triples \(R,W,J\) in \texttt{BHP8PanelData}. In each triple \(R\) is an orthogonal projection of trace three. The matrices have images in the indicated nine-space. Their nine products \(X^*Y\), for \(X,Y\) in the triple, are the entries of the displayed Gram matrix times \(R\). The six displayed action formulas hold with \(R,W,J\) in place of \(e,f,j\). All these tests use only multiplication and traces over \(\Q(\zeta_8)\). The 53 matrix checks and the trace checks are collected in \texttt{BHP8PanelComplete}. Applying the three matrices to an orthonormal basis of the image of \(R\) gives the three frames.

In the real span of a frame the two maps are rotations of cosine \(c\) about axes with inner product \(t\). In the first block these rotations have infinite order since twice the cosine is a nonintegral rational number. Taking fourth powers kills both other blocks. The closure thus contains the two full circles on the first block, which generate \(SO(3)\) since the axes are not parallel.

On the second block, \(UV\) is a product of two quarter-turns. The cosine of its half-angle, up to sign, is \((1-t)/2=1/3\), so its rotation has cosine \(-7/9\) and infinite order. Cancel its first block by the rotations just obtained. The remaining rotation acts trivially on \(M\), and its powers give a full circle on \(L\). Conjugating by \(U\) gives a different axis. Indeed a line invariant under a quarter-turn must be its axis, and a vector fixed by both the first quarter-turn and the product would be fixed by the second quarter-turn as well. This gives the second \(SO(3)\).

Removing the rotations from \(U\) leaves a central element acting by \(I,-I,U|_M\), respectively. The remainder of \(V\) is its inverse. The traces on \(M\) give multiplicities \(12,2,2,2\) at \(1,-1,i,-i\), so the central factor has order four and meets the two rotation factors trivially. For \(U\) alone the fourth powers generate just the first circle. This proves both group descriptions.

Only the identity component of each group can attain trace of modulus 36. On that component the traces for \(C,G\) are \(30+6\cos s\) and \(24+6\cos s+6\cos t\). The circle variable is uniform on \([-\pi,\pi]\); a rotation angle in \(SO(3)\) has weight \((1-\cos s)\,ds/(2\pi)\) for these even functions. Near zero the normalized traces are \(1-s^2/12+O(s^4)\) and \(1-(s^2+t^2)/12+O((s^2+t^2)^2)\). Gaussian integration, with component weight \(1/4\), gives the two constants in the statement.

Finally let \(8\mid q\) and \(L_q=B(F_q)\). A unit \(u\bmod q\) acts on the Fourier factor by \(L_q^{u^{-1}}\). Its seed component in \(C_4\) is \(u\bmod4\), since the two remainders for \(U,V\) are inverse and complex conjugation supplies the two remaining twists. Since \(u^{-1}\equiv u\bmod4\) for odd \(u\), the two finite exponents agree modulo four in both groups. This is the only restriction. Indeed they project onto their first factors and contain \((1,L_q^{4j})\) for all \(j\), since powers of \((B_1,L_q)\) with exponents \(4j+q\ell\) have fixed Fourier part, trivial seed component modulo four and dense rotations in the seed circle as \(\ell\) varies. In the identity sector average the Fourier trace over these powers. The common factor in both main terms is \(\#\{(a,b)\bmod q:q\mid4ab\}\); its positivity preserves the leading ratio. The other sectors have an exponential trace loss.
\end{proof}

\begin{proposition}[The twelfth-root tower]\label{prop:twelve-berezin}
For the ordinary tensor powers \(H^{\otimes r}\) of the matrix in~\eqref{eq:twelve}, of order \(N=6^r\), the full real defect is asymptotic to \(\sqrt3 N^2/(4\sqrt{\pi r})\), while its rational defect is \(O(N^2r^{-15/2})\). The relative upper bound \(O(r^{-7})\) persists after dephasing and along the ordinary powers of \(H\otimes F_q\) at any fixed exact level \(q\) divisible by twelve.
\end{proposition}
\begin{proof}
We first determine the cyclic contribution without diagonalizing a \(36\times36\) matrix. Write \(P=6B_1\). With \(z=\zeta_{12}\), multiply in \(\Z[z]/(z^4-z^2+1)\) using~\eqref{eq:berezin}. The two checks are
\[
  (P^4-1296I)(P^2+8P+36I)=0,\qquad \tr(P^4)=31296.
\]
Thus \(B_1\) has eigenvalues among the fourth roots of unity and \(\lambda,\bar\lambda=(-2\pm i\sqrt5)/3\). The trace of the fourth power gives multiplicity three for each of the latter two. Their sum is not an algebraic integer, so the fourth powers generate a circle in the closure. The determinant is a root of unity, as are the determinants of all twists. On the circle the trace is \(30+6\cos s\). It remains to find the index of the circle. In fact, squaring the entries in~\eqref{eq:berezin} gives
\[
36\tr(B_1^2)=\sum_{a,b}\left|\sum_j(H_{aj}\overline{H_{bj}})^2\right|^2\le816.
\]
For a direct check, in each row of this sum at most two summands exceed 16 and each is at most 36. The supplement proves this bound for all such order-six matrices at level twelve. If the fourth-root part contained only signs, its contribution to \(\tr(B_1^2)\) would be 30, and the other six eigenvalues could reduce this by at most six. This contradicts the bound. Thus the index is four. At the identity the normalized trace is \(1-s^2/12+O(s^4)\). This is the only peak of absolute value one, by the common fixed vector. Its contribution to the normalized moment is asymptotic to
\[
 \frac{1}{8\pi}\int_{\mathbb R}e^{-rs^2/12}\,ds
 =\frac{\sqrt3}{4\sqrt{\pi r}}.
\]

For the joint group we exhibit fifteen independent tangent vectors. First read the rows of~\eqref{eq:twelve} in order \(015234\) and the columns in order \(250134\), with indices starting at zero. These permutations conjugate all four operators by the same permutation. For a word \(w\) of units let \(B_w\) be their product in the indicated order, with \(B_{\varnothing}=I\). Use
\[
 X(v,w)=B_w(B_v^4-B_v^{-4})B_w^{-1}.
\]
The middle factor is tangent to the circle of fourth powers, since it acts by opposite imaginary scalars on the two moving eigenspaces and vanishes elsewhere. Each conjugate is therefore tangent to \(G\).

In each line below the first two entries select a column \(X(v,w)\). Independently, the last two select a row of the test matrix, the real or imaginary part of the entry at \((a,b)\). Flatten a cell \((i,j)\) to \(6i+j\).
\[
\begin{array}{ccrc@{\qquad\qquad}ccrc}
 v&w&(a,b)& &v&w&(a,b)&\\ \hline
 1&\varnothing&(0,2)&\Im & 1&(11,5)&(1,16)&\Im\\
 5&\varnothing&(0,12)&\Im & 1&(1,7)&(2,2)&\Im\\
 1&(5)&(0,1)&\Re & 1&(7,7)&(2,4)&\Re\\
 1&(7)&(0,16)&\Im & 1&(11,7)&(2,13)&\Re\\
 5&(1)&(1,2)&\Im & 5&(1,1)&(2,4)&\Im\\
 5&(11)&(1,16)&\Re & 5&(5,1)&(2,16)&\Re\\
 1&(1,5)&(0,16)&\Re & 5&(7,1)&(2,16)&\Im\\
 1&(5,5)&(1,12)&\Im
\end{array}
\]
The entries lie in \(\Z[1/6,\sqrt3]\). Reduce modulo 13 with \(\sqrt3=9\). One can evaluate each entry twice, at \(i=5,-5\), taking the sum divided by two or the difference divided by ten. The resulting matrix is invertible. The supplement gives a right inverse in \texttt{BHP9FreshGridData} and checks all 225 entries of the product. This proves \(\dim G\ge15\). The ordinary-power estimate follows by Theorem~\ref{thm:butson-index}. Inflation preserves both dimensions and changes the leading constants by positive finite factors.
\end{proof}

\subsection{Straight and curved motions at the opening matrix}
The unique rational dephased direction of~\eqref{eq:six} has a binary generator with rows \(000000,000000,000110,001111,001111,000110\). Grouping row-pair coefficients by equal height differences shows that every group sums to zero. Hence its entire line gives straight phase curves. By the frequency-partition argument at the end of Section~\ref{sec:classification}, no other dephased straight direction exists.

The four-dimensional real tangent has a basis of velocities of analytic curves. Use the coordinates
\[
 (X_{23},X_{12},X_{11},X_{14})
\]
in the original matrix, with indices starting at zero. These determine a dephased tangent uniquely. Deleting the four corresponding columns in each half of the doubled matrix of Section~1 leaves rank 42 on 42 columns, so projection onto these coordinates is an isomorphism.

For two local parametrizations put~\eqref{eq:six} in Karlsson's block form~\cite[(2.4), Proposition~4 and Corollary~6]{Karlsson}. Read rows and columns in the orders \(012345,041325\) for the first chart and \(012435,031425\) for the second. In each case all nine two-by-two blocks are Hadamard. With \(a\) the central block and \(Z_1,Z_3\) its neighbours above and to the left, recover \(A=Z_3^*aZ_1^*/2\) and \(B=-F_2-A\). The values of \((|A_{11}|^2,|B_{11}|^2)\), using Karlsson's one-based indices, are \(1-\nobreak\sqrt2/2,1+\nobreak\sqrt2/2\) in the first chart and reversed in the second. Thus neither M\"obius map in~\cite[(5.1) and Proposition~10]{Karlsson} degenerates. The point on the two-sphere of traceless self-adjoint unitaries and the phase \(z_1\) determine the other phases locally by analytic square roots chosen at the displayed matrix. Conversely \(A\) recovers the sphere point by Proposition~4 of~\cite{Karlsson}, and \(Z_1\) gives \(z_1\). Hence each chart is an immersion of dimension three.

Returning to the original coordinates, the fixed leading block in the first chart forces \(X_{14}=0\). The two entries \(z_1,-z_1\) in the second force \(X_{11}=X_{14}\). By dimension these are the two tangent hyperplanes. In the four coordinates above take velocities \(e_1,e_2,e_3\) from the first and \(2\sqrt2(e_3+e_4)\) from the second. Here \(e_3+e_4\) lies in the second hyperplane, and we are free to rescale its curve parameter. Their determinant is \(2\sqrt2\), so three velocities remain independent modulo the straight line. This basis calculation alone does not integrate arbitrary combinations.

For a complex Hadamard matrix \(K\) of order \(m\), using the first chart independently in each outer row gives an immersed \(3m\)-parameter family at \(K\otimes H\). Summing over the outer column gives orthogonality between different outer rows. The slice of arrays independent of the outer column and dephased within each seed copy is defined over \(\Q\). Both the slice and the rational tangent span are defined over \(\Q\). Their intersection is therefore its own rational tangent span, of dimension \(m\), since the equations on the slice are \(m\) independent seed systems. Thus at least \(2m\) of the chart dimensions remain modulo the rational span.

\subsection{The local solution set under regular reconstruction}
We now keep the row and column labels fixed and the first row and column equal to one. A conclusion about the \emph{whole} labelled dephased germ uses the computer-assisted regular reconstruction theorem of C\'ardenes Wuttig and Tindall~\cite[Definition~20, Theorem~21, (64)--(66), (69) and Lemma~S.7]{CWT}. We check its hypotheses and then give local coordinates at the double root. Reorder the rows of~\eqref{eq:six} by \(021345\) and the columns by \(235014\), then dephase. In the upper left three-by-three block, the four interior entries in row order are \((a,b,c,d)=(\zeta_8^3,-i,i,-1)\). The squared determinant moduli of this block and its neighbours to the right and below are \(4,8,8\). The horizontal and vertical coordinate cubics have roots with respective exponent lists \((2,4,7)\) and \((4,6,7)\) modulo eight, hence simple roots.

Here are the other nonvanishing tests. In the notation of~\cite[(S.2.8)--(S.2.9), (S.2.18)--(S.2.27) and (S.2.41)--(S.2.42)]{CWT}, substitution gives
\[
\begin{aligned}
 (\delta_h,\delta_v)&=(2+2\sqrt2,2),\\
 (c_{6,h},c_{6,v})&=16(1-i)(2-\sqrt2,\sqrt2).
\end{aligned}
\]
The squared moduli of the companion denominators in the listed root orders are
\[
\begin{aligned}
 &(48+32\sqrt2,48+32\sqrt2,272+192\sqrt2),\\
 &(48+32\sqrt2,48-32\sqrt2,16).
\end{aligned}
\]
All these quantities stay nonzero nearby. The horizontal product \(u\) satisfies \(u^2-U_hu+V_h=0\), and the vertical product is fixed by the affine minus matching in~\cite[(S.2.42)]{CWT}. At the seed we have \(U_h=-\sqrt2(1+i)=-U_v\) and \(V_h=V_v=i\), so each product quadratic has a double root.

Choose the local analytic square root \(w\) of \(V_h\) with \(w=-\zeta_8\) at this point. On the phase torus \(\lambda=U_h/w\) is real by the reciprocal quadratic~\cite[(S.2.24)]{CWT}. Writing \(u=we^{i\tau}\) gives \(\lambda=2\cos\tau\), with \(\lambda=2\) at the seed. Substitution of \(d=-e^{i\theta}\) in~\cite[(S.2.25)]{CWT} gives
\[
 \left.\frac{d}{d\theta}\left(\frac{U_h^2}{V_h}-4\right)\right|_{\theta=0}=34+24\sqrt2 .
\]
Thus the implicit function theorem determines \(\theta\) from the angles of \(a,b,c\) and \(\tau\). The normalized discriminant is \(-4\sin^2\tau\le0\) on both sides of zero. The cited theorem therefore gives a Hadamard matrix, depending analytically on these parameters by the matching formula and the local labelling of the simple cubic roots.

Recover \(u\) as the product of the three horizontal coordinates. The first three angles and the near-zero branch of \(\arg(u/w)\) give an analytic left inverse, so the family has rank four even at the double root. Choose 21 orthogonality equations with independent derivatives. Their common zero set is locally a four-manifold. The rank-four family is open in it, so the remaining equations vanish there too. Conditional on the reconstruction result, the entire labelled dephased germ is a smooth real-analytic four-manifold. The two Karlsson charts and the vanishing horizontal discriminant place this matrix in both the Karlsson sector and the regular product ramification set of~\cite{CWT}. Theorem~\ref{thm:fixed-level-relative-defect} uses neither this input nor the conclusion about the germ.

\section{Large absolute gaps and gaps with a positive limiting share}\label{sec:gap}
A large difference does not force a small quotient: compare \(d_\R-d_\Q\) with \(d_\Q/d_\R\). The fixed-five tower of Section~\ref{sec:five} has vanishing quotient and gap density \((d_\R-d_\Q)/N^2\) tending to zero. In this section we obtain a positive gap density at every level where equality fails. A fifth-root example with positive limiting quotient will separate these two conclusions explicitly.

\subsection{Exact defects for the prime inversion family}
Let \(\pi\) denote inversion on \(\mathbb F_p^\times\), with \(\pi(0)=0\), and let \(\Gamma(m)=\sum_{j=0}^{m-1}\gcd(j,m)\), where \(\gcd(0,m)=m\).
\begin{theorem}[A prime inversion family]\label{thm:butson-defects}
For prime \(p\ge5\), put \(F_{aj}=\zeta_p^{aj}\), \(J_{aj}=\zeta_p^{a\pi(j)}\). Then
\[
 H_p=\begin{pmatrix}F&F\\J&-J\end{pmatrix}\in BH(2p,2p),\qquad
 d_\R(H_p)=\frac{9p-3}{2}+\Gamma(p-1),\qquad d_\Q(H_p)=5p-1 .
\]
The gap is at least \(2p-5\). At \(p=5\) the dephased pair is \((10,5)\), different from both order-ten examples in the introduction and Section~\ref{sec:five}.
\end{theorem}
\begin{proof}
The diagonal blocks of the row Gram are \(2pI\) and the off-diagonal blocks cancel. The same matrix occurs as the border of a cyclic pair \((S,S)\). Take a generator \(g\) of \(\mathbb F_p^\times\) and \(S_j=\zeta_p^{g^j}\). It has correlation \(\sum_{x\ne0}\zeta_p^{(1-g^s)x}=-1\) at every nonzero shift \(s\bmod(p-1)\). Use the \emph{even} alphabet parameter \(k=2p\) and length \(p-1\) in Kotsireas, Liu and Winterhof~\cite[(8) and Theorem~5, Part~II]{KLW}. Both sequence sums are \(-1\), so their border parameters are \(x=y=1\). Relabel the nonzero core columns by \(j=g^c\) and the upper and lower core rows by \(a=g^{-r},-g^r\), respectively. The conjugate transpose in the lower blocks gives the inverse column exponent.

On the two horizontal halves of the velocity array take sums and differences. The upper and lower sums independently obey the tangent systems at \(F,J\), each of full dimension \(2p-1\) over either field. Indeed for a prime Fourier matrix the column frequency zero has \(p\) free row values, and at every nonzero frequency row values are constant under a generator of the row group. Row and column phases already span these \(2p-1\) dimensions over \(\Q\). The differences \(D,E\) satisfy the cross equations
\[
 \sum_j \zeta_p^{aj-b\pi(j)}(D_{aj}-E_{bj})=0,\qquad a,b\in\mathbb F_p.
\]
For rational \(D,E\), put \(x_j=D_{0j}, y_j=E_{0j}\). The origin gives \(\sum x_j=\sum y_j\). With just one nonzero row index the unique rational relation among the \(p\) roots forces \(D_{aj}=y_j+\alpha_a\), \(E_{bj}=x_j+\beta_b\) for nonzero \(a,b\). With both indices nonzero, the exponent map misses some value: \(j\ne0\) pairs with \(-b/(aj)\), with at most two fixed points. The sums of \(y_j-x_j+\alpha_a-\beta_b\) on all fibres must be equal and hence zero. Summing over fibres gives the same \(\alpha_a=\beta_b\) for all nonzero indices. At \(b=-aj^2,\ j\ne0\), the fibre of \(2aj\) is the singleton \(j\), so \(x_j=y_j\), including \(j=0\) by the sum relation. Conversely this vector and one constant solve all the equations. The rational cross dimension is \(p+1\).

For real coefficients take the Fourier transform in the row indices. Fixing columns \(k\) of \(D\) and \(u\) of \(E\), write \(d_k(v)=\sum_aD_{ak}\zeta_p^{-av}\), \(e_u(v)=\sum_bE_{bu}\zeta_p^{-bv}\). Multiplication by \(\zeta_p^{-au+b\pi(k)}\) and summation show
\(d_k(u-k)=e_u(\pi(u)-\pi(k))=:f(k,u)\). Each side reindexes all the Fourier coefficients of its array bijectively. For \(D,E\) real, the involutions \(I(k,u)=(k,2k-u)\) and \(J'(k,u)=(\pi(2\pi(u)-\pi(k)),u)\) send \(f\) to \(\bar f\). Each cycle of \(IJ'\) either pairs with a conjugate cycle or carries a real constant; thus the real dimension is the number of cycles. Outside \(u=0\) or \(k/u=0,1/2\), the ratio \(r=k/u\) is preserved and \(u\) is multiplied by \((2r-1)^{-1}\). These multipliers are all units except \(-1\), and multiplication by the \(j\)th power of a generator has \(\gcd(j,p-1)\) cycles. The remaining nonzero sites form \(p-1\) triples \((0,u),(u/2,0),(-u/2,-u)\); the origin is fixed. The excluded multiplier \(-1\) would have contributed \((p-1)/2\) cycles. Thus the total is \(\Gamma(p-1)-(p-1)/2+(p-1)+1=\Gamma(p-1)+(p+1)/2\). Adding the two Fourier dimensions gives the stated defects. For even \(m=p-1\), the zero exponent contributes \(m\), each other even exponent at least two, and each odd exponent at least one; the lower bound on the gap follows.
\end{proof}

\subsection{Amplification at every exact level where equality fails}
Write \(g(J)=d_\R(J)-d_\Q(J)\). For arbitrary complex Hadamard matrices, not necessarily Butson,
\begin{equation}\label{eq:amplification}
 g(K\otimes H)\ \ge\ d_\Q(K)g(H)+d_\Q(H)g(K).
\end{equation}
For a short proof let \(U_H\) be the real span of rational tangents and \(P_H\) its orthogonal projection. The matrix \(P_H\) is rational: if the columns of \(S\) form a rational basis, \(P_H=S(S^tS)^{-1}S^t\), with zero projection for the empty basis. Its complexification commutes with \(B(H)\), a unitary fixing \(U_H\). Since \(B(K)\) is the identity on \(U_K\), the real fixed space in the range of \(P_K\otimes(I-P_H)\) for the tensor operator is \(U_K\otimes(T_H\cap U_H^\perp)\). It has no nonzero rational point: expansion in a rational basis of \(U_K\), using a rational left inverse, would give rational tangents of \(H\) orthogonal to \(U_H\). Thus this rational projection preserves the tensor fixed space and kills the real span of its rational points. The same holds for \((I-P_K)\otimes P_H\). Their ranges are disjoint, giving~\eqref{eq:amplification}. In particular \(g(H^{\otimes r})\ge r d_\Q(H)^{r-1} g(H)\), since tensor products of rational tangents are rational tangents. The inversion matrix \(H_5\) of Theorem~\ref{thm:butson-defects} is dephased and contains fifth roots and their negatives, hence has exact level ten. Tensoring it with a real Walsh matrix of order \(2^r\) keeps this level and gives gap at least \(5\cdot2^r\).

\begin{theorem}[Quadratic gaps at a prescribed level]\label{cor:least-butson-alphabet}
Equality \(d_\R=d_\Q\) holds for every Butson matrix over \(\mu_q\) exactly for \(q=1,2,3,4,6\). For any other \(q\) and any prime \(p\mid q\), there are exact-level-\(q\) matrices of orders \(N=q^2p^r\) with \(g=\Theta_q(N^2)\). The order-\(q^2\) seed already has \(g\ge\varphi(q)(\varphi(q)-3)\). For \(q=5\) an explicit order-25 seed has dephased defects \(64,40\), and its products with \(F_5^{\otimes r}\) have exact gap \(24N^2/625\).
\end{theorem}
\begin{proof}
The equality alternative follows from Theorem~\ref{thm:fixed-level-relative-defect} and the rational equations of the small alphabets. To prove the positive gap density, apply~\eqref{eq:block} with one scalar inner coordinate over \(\Z/q\Z\), using \(\pi_0=(0\ 1)\), all other permutations the identity. Here a zero-fixing permutation is unnecessary: orthogonality still holds, and the rows \((0,0),(1,0)\) and columns \((0,0),(1,0)\) give the quotient \(\zeta_q\). Fix a unit \(u\ne\pm1\). Choose a unit \(t\ne-1\) with \((1\pm u)t\ne-1\); at least \(\varphi(q)-3\) remain since each unit multiplier forbids only one value and a nonunit forbids none. Put \(j=1+t,\ x=-ut\); then \(j,j\pm x\) avoid 0 and 1.

For a unit \(d\), let \(j_s=j-sxd^{-1}\) and form the complex array
\[
 X_{(s,a),(v,y)}=\mathbf1_{y=j_s}\zeta_q^{ax-dv}.
\]
For rows \((s,a),(r,b)\) in the ordered system at \(H\), summing over \(v\) kills all pairs except \(s-r=d\). In the latter case \(j_r=j_s+x\), and the two terms coincide, since the relevant positions avoid the transposition whenever \(s\) or \(r\) is zero. Thus \(X\) is in the complexification of \(T_H\). For the conjugate \(H^{[u]}\), the rows \(s=0,\ r=-d/u,\ a=1\) give residual \(q(\zeta_q^u-1)\zeta_q^{-ubj}\) as \(b\) varies. Different \(d\)'s occupy different outer row differences; the allowed \(j\)'s give independent Fourier columns. These residuals therefore have rank at least \(\varphi(q)(\varphi(q)-3)\), and the complexified rational tangent gives zero residual. This proves the seed bound.

The same transposition seed has a positive limiting gap density. In the coordinates of~\eqref{eq:fibre-map} the generators act by permutations. Starting at \((0,1,0,1)\), the steps \(\phi_u,\phi_1\) in that order leave last coordinate \(u+1\), whereas the reverse order gives \(2\). Indeed the first step leaves the zero block, and the second stays away from it since \(u\ne-1\). Thus \(G\) is nonabelian and \(C\subsetneq G\). In the average of the \(r\)th powers of the normalized fixed point counts, only the identity contributes in the limit. For the ordinary tensor powers the gap divided by the square of the order therefore tends to \(1/|C|-1/|G|>0\).

For the Fourier matrix \(K\) of \((\mathbb F_p)^r\), let \(M=p^r\). In column Fourier coordinates the row equation at frequency \(e\) is \(\widehat X_a(e)=\widehat X_{a-e}(e)\). At \(e=0\) there are \(M\) free coefficients; at each nonzero \(e\), the row is constant on the \(M/p\) cosets of the line it spans. These dimensions all belong to the rational tangent: the Galois automorphisms rescale \(e\) by units and leave its line unchanged. Thus \(d_\Q(K)=M+M(M-1)/p\). Apply~\eqref{eq:amplification} to the seed, whose exact level is retained in the product. The upper bound is the dimension \(N^2\) of the phase array.

For the order-25 seed use inversion fixing zero in the block \(s=1\) and the identity elsewhere. The common Fourier permutation~\eqref{eq:fibre-map} works for arbitrary choices of the \(\pi_s\). Its cyclic and joint orbit counts are the full defects. For this particular inversion seed the two dephased systems of 576 columns have ranks \(512,536\), the first over \(\Q(\zeta_5)\) and the second after rational coefficient expansion. For any prime \(p\) and any such block permutations, writing \(T\) for either full defect of the seed, its product with \(F_p^{\otimes r}\) has full defect
\begin{equation}\label{eq:prime-tensor}
 (T-p(p-1))M^2+p(p-1)M .
\end{equation}
To count it, at zero outer frequency there are \(M\) copies of the base calculation. At each nonzero \(e\) there are \(M/p\) cosets of the outer frequency line. Write \(\tau\) for the position in a coset, changing by \(-v^{-1}\) under the \(v\)th generator of~\eqref{eq:fibre-map}. At \(\delta\ne0\) the invariant \(s-\delta\tau\) splits each base orbit into \(p\) orbits, each projecting bijectively onto it. At \(\delta=0\) the base contributes \(p^2+p(p-1)\) orbits: \(x=0\) gives fixed points and \(x\ne0\) gives translations of \(\pi_s(y)\). With \(\tau\) adjoined there are \(p^3\) orbits, indexed by \(s,x,\pi_s(y)+x\tau\); \(v=1\) is transitive on each. This yields \(pT-p^2(p-1)\) orbits per coset, for either set of generators. Summing over frequencies gives~\eqref{eq:prime-tensor}. The gap is therefore multiplied by \(M^2\), proving the quintic formula. For the inversion seed at \(p=5\) the dephased product dimensions are \(93M^2-30M+1\) and \(69M^2-30M+1\), respectively.
\end{proof}

\subsection{A fifth-root tower with a positive limiting quotient}
For any odd prime \(p\), take an arbitrary permutation \(\pi\) in block \(s=0\) of the order-\(p^2\) construction and the identity in every other block. Put
\[
 \rho_c(y)=2c-\pi^{-1}(2\pi(c)-\pi(y)),\qquad
 D_c=\{(\pi(c)-\pi(y))/(c-y):y\ne c\}.
\]
Let \(b_c\) count the cycles of \(\rho_c\), and let \(m_c\) be the index in \(\mathbb F_p^\times\) of the group generated by all \(d/d'\), \(d,d'\in D_c\). For \(\delta\ne0\), the first return at \(v=1\) in~\eqref{eq:fibre-map} is the product of ordinary and \(\pi\)-coordinate reflections about \(c\), giving \(b_c\) cycles. As \(v\) varies, a nonzero ordinary frequency \(d\) is joined to a special frequency \(n\) by some generator exactly when \(n/d\in D_c\). A path of two edges multiplies by a secant slope ratio, giving \(m_c\) orbits, plus one at zero. The \(\delta=0\) contribution is \(2p^2-p\) for both. Thus
\[
 d_\R=2p^2-p+(p-1)\sum_c b_c,\qquad
 d_\Q=3p^2-2p+(p-1)\sum_c m_c .
\]
Equality holds exactly for affine \(\pi\). Indeed, off \(c\) the two reflections are fixed-point-free involutions; their product has an even number of cycles. Equality forces \(m_c=b_c-1\) at each centre (real cycles refine joint orbits there), hence all \(m_c\) are even. All slopes incident to a centre then have the same quadratic character; the common secant at any two centres makes that character global. Scale to make every secant a square, and put \(h=(p-1)/2\). The identities \((\pi(x)-\pi(y))^h=(x-y)^h\) for \(h+1\) distinct values of \(y\) imply by Vandermonde inversion that each function \(\pi(x)^j,\ j\le h\), has polynomial degree at most \(h\). If \(d=\deg\pi\ge2\), choose \(j=\lfloor h/d\rfloor+1\), so \(h<jd\le p-1\), a contradiction. Conversely affine \(\pi\) gives a Fourier matrix up to permutations and phases.

To see the secant slope in coordinates, use~\eqref{eq:fibre-map}. For \(\delta\ne0\), write \(c=y+sx/\delta\). Between ordinary blocks the changes \(s\mapsto s-\delta/v\) and \(y\mapsto y+x/v\) preserve \(c\). At the exceptional block \(s=0\) we have \(c=y\). On entering that block from \(s\ne0\), we have \(v=\delta/s\), so for \(x\ne0\) the ratio of the new frequency to \(x\) is \(v(\pi(c)-\pi(y))/x=(\pi(c)-\pi(y))/(c-y)\).

For inversion and \(p\ge5\), \(b_0=p,\ m_0=2\), while \(b_c=3,\ m_c=1\) for \(c\ne0\). At a nonzero centre scale to \(c=1\): in coordinates \((y-1)^{-1}\) the return adds two except for the two arrows \(-2\mapsto1,\ -1\mapsto2\), which close two cycles. The rescaled slope set lacks just one nonzero value.

For \(p\ge5\) and \(\pi=(0\ 1)\), the return at \(c\ne0,1\) is the product of \((0\ 1)\) and \((2c\ \ 2c-1)\); these coincide at \(c=1/2\) and are disjoint otherwise. At \(0,1\) it has three cycles. The slope set at the other centres is \(\{1,t,t^{-1}\}\), with \(t=(c-1)/c\), and \(m_0=m_1=1\). This gives \(\sum b_c=p^2-4p+12\) and \(\sum m_c=\Gamma(p-1)-p+3\). Subtracting \(2p^2-1\) from the full dimensions gives the dephased pair \((4(p-1)^2,\,2p(p-1))\) for inversion and \(((p-1)(p^2-4p+11),\,(p-1)(\Gamma(p-1)+2))\) for a transposition.

The transposition gap is asymptotic to \(p^3\): \(\Gamma(n)\le n\tau(n)\le2n^{3/2}\) and the rational share tends to zero. This limit lets the alphabet \emph{vary} with \(p\). The bound \(b_c\le p,\ m_c\ge1\) gives the matching asymptotic upper bound \(p(p-1)(p-2)\) for the largest gap in the one-permutation family. The transposition need not be the finite maximizer: at \(p=7\), the permutation with successive images \((0,1,2,4,6,5,3)\) gives 289 cyclic and 181 joint orbits in~\eqref{eq:fibre-map}, a gap of 108 rather than 90.

\begin{proposition}[A positive limiting rational share]\label{prop:quintic-self-tensor}
Use \(\pi_1=(0\ 1)\) and the identity in the other four blocks at \(p=5\), and call the resulting matrix \(J\). For \(N=25^r\),
\[
 \frac{d_\R(J^{\otimes r})}{N^2}\longrightarrow\frac1{10},
 \qquad
 \frac{d_\Q(J^{\otimes r})}{N^2}\longrightarrow\frac1{6\,635\,520}.
\]
The ratio \(d_\Q/d_\R\) tends to \(1/663\,552\), also after dephasing. Among all order-25 seeds of the same block form with arbitrary \(\pi_s\), this one maximizes the limiting absolute gap divided by \(N^2\).
\end{proposition}
\begin{proof}
A single permutation acts diagonally on the \(r\) transformed phase coordinates. The defects are the Burnside moments \(|L|^{-1}\sum_{u\in L}\operatorname{fix}(u)^r,\ L=C,G\), on a base of 625 letters. Only the identity fixes all letters, so the normalized limits are the reciprocals of the group orders.

For this \(J\), \(B_1\) has 25, 56 and 32 cycles of lengths \(1,5,10\), respectively, giving \(|C|=10\). The identity, fifth power and remaining eight elements fix 625, 305 and 25 letters. Thus the dephased real defect at power \(r\) is \((625^r+305^r-12\cdot25^r)/10+1\). For the rational defect subtract \(2\cdot25^r-1\) from the average of \(\operatorname{fix}(u)^r\) over \(u\in G\).

We compute the joint group on forty modes. Put \(P=(0\ 1)\) and, for \(w\ne0\), set
\[
 C_{a,w}(d)=\frac{P(a+wd)-P(a)}{w},\qquad E_{a,w}=C_{a,1}^{-1}C_{a,w}.
\]
For \(\delta\ne0\) write each mode in~\eqref{eq:fibre-map} uniquely as
\[
 (s,\delta,y,x)=(1+j\delta,\delta,a+jd,-D),\qquad
 D=\begin{cases}C_{a,1}(d)&j=0,\\ d&j\ne0.\end{cases}
\]
Indeed \(s\) gives \(j\), and either \(x\) gives \(d\) directly or \(y\) gives \(a\) first. Substitution of \(w=v^{-1}\) sends \(j\) to \(j-w\), preserving \(a,\delta\). The new \(d\) is \(E_{a,w}(d)\) on arrival at zero, \(E_{a,-w}^{-1}(d)\) on departure from zero, and \(d\) otherwise.

The slope maps are independent of \(\delta\). For \(a=0,1,4\), respectively, multiplication of \(d\) by \(2,-2,-1\) intertwines every \(E_{a,w}\) with \(E_{2,w}\), by substitution in the four nonzero residues. At \(d=0\) only \(j\) changes. For \(\delta=0\) the mode keeps \(s,x\) and adds \(wx\) to \(\pi_s(y)\). This action is determined by the same sum of the \(w\)'s that shifts \(j\). Hence the modes with \(a=2,3\), \(\delta=1\) and \(d\ne0\) give a faithful action.

The clock contributes a factor five. For \(w=1,2,3,4\), direct substitution gives
\[
 (E_{2,w})_w=(1,(234),(143),(12)(34)),\qquad
 (E_{3,w})_w=(1,b,b,1),\qquad b=(14)(23).
\]
At each clock position record the first action modulo the Klein four-group in \(A_4\) and the second in \(\langle b\rangle\). Identify these quotients with \(\Z/3\Z\) and \(\Z/2\Z\), choosing the common class of the two three-cycles as the first generator. A step contributes opposite labels on arrival and departure. The word of steps \(2,4,4\) has zero clock shift and contributes \((1,1)\) at starting position two and its negative at zero. Conjugating by the unit step translates these differences, so the labels realize all \(6^4\) lists with sum zero.

Five unit steps act by the same nonidentity Klein element at all positions. Its commutator with a lift of a generator difference at positions \(i,j\) acts by nonidentity Klein elements just there, since a three-cycle permutes the three nonidentity elements cyclically. A second commutator using \(i,k\) with \(k\ne i,j\) isolates position \(i\). Conjugation then supplies its whole Klein group. The kernel therefore has order \(4^5\). Hence the order is \(5\cdot6^4\cdot4^5=6\,635\,520\). The first two pairs of full moments are \(113,89\) and \(48865,24625\).

For optimality, apply a common permutation to the inner columns to make one block the identity. Independent affine changes of the other four outputs normalize their values at 0 and 1, leaving \(6^4=1296\) cases. Counting the cyclic and joint orbits on the 625 letters gives the following distribution; the columns count normalized seed arrangements, not inequivalent Hadamard classes:
\[
 \begin{array}{c|rrrrrr}
 d_\R&77&81&85&89&113&145\\ d_\Q&69&69&69&69&89&145\\
 \text{arrangements}&400&620&200&50&25&1
 \end{array}
\]
The maximal seed gap is thus 24, giving maximal gap density \(24/625\) for products with the elementary abelian Fourier matrices by~\eqref{eq:prime-tensor}. Counting cycles of the first generator gives one seed with cyclic order 5, twenty-five with cyclic order 10, and the rest with cyclic order at least 40. The first is Fourier. In each order-ten case four block permutations coincide. Compose all five on the right with the inverse of the common permutation. The exceptional permutation is then nonaffine. Left and right affine translates of \((0\ 1)\) cover all 100 nonaffine permutations of five points; these seeds are therefore equivalent to \(J\). The remaining gap densities are at most \(1/40<1/10-1/6\,635\,520\). This finite optimality is among the stated order-25 block seeds, not all fifth-root Hadamard matrices.

\end{proof}

The order-25 inversion example above uses the exceptional permutation \((2\ 3)\) in block one. If \(H_{\rm inv}\) denotes this seed, then
\[
 (H_{\rm inv})_{(s,a),(t,y)}
 =\zeta_5^{2a} J_{(s,a),(t,y-2)} .
\]
Indeed, translating by two conjugates \((0\ 1)\) to \((2\ 3)\), which is inversion fixing zero. In the four ordinary blocks the row factor cancels the shift. Thus either seed has the same full dimensions after tensoring with \(F_5^{\otimes r}\). At \(M=5^r\) these are \(93M^2+20M\) and \(69M^2+20M\), and their ratio in rational-to-real order tends to \(23/31\).

Thus the same order-25 seed has very different limiting rational shares depending on the tensor partner. Its self-powers have limiting share \(1/663\,552\), while the Fourier products retain nearly three quarters. Both have a gap of order \(N^2\). By contrast, the isolated order-ten seed of Section~\ref{sec:five} drives the rational share to zero while the gap divided by \(N^2\) tends to zero too. All these counts concern the linearized equations. They leave open which additional real directions integrate to curves.

\section*{Exact computations}
The supplement gives the matrices and exact checks for the tangent systems, the polynomial minors of Proposition~\ref{prop:dita}, the rotation spaces and the fifteen directions at level twelve. It also checks the 1296 normalized quintic arrangements. A separate program takes two files from the catalogue of~\cite{LOS} as input. It checks the opening example and recomputes the gaps on the supplied list of 143 representatives. Completeness of that list is due to~\cite{LOS}.

The programs also offer independent checks by other methods, including commutators modulo 97, ranks modulo 541, a torsion test with 334 exponents, a minor modulo 1009 and a stabilizer chain on the forty modes. The proofs above do not require these auxiliary calculations.

\section*{Formal verification}
On 2026-12-28, the deposited package built and replayed with Lean 4.37.1, the independent checker nanoda accepted its roots, and the proofs used only Classical.choice, Quot.sound and propext. Lean verifies the main theorem, the twelve numbered results and 26 further claims listed in the supplement. Two of the further claims are conditional. The proof of minimal order assumes the cited classifications through order five. The description of the entire local solution set in Section~\ref{sec:six} assumes the reconstruction theorem of~\cite{CWT}. Lean checks the gaps on the 143 matrices supplied by~\cite{LOS}. Completeness of the list comes from that source.

The Lean kernel replay covered all 1,580 modules in a fresh build. For each claim, nanoda checked the statement, the theorem and the proof that they agree. These 117 declarations and their dependencies span 1,564 modules.

For Theorem~\ref{cor:least-butson-alphabet}, Lean proves both the gap bound and the limit for the same transposition seed. In the prime Fourier product calculation the formal proof transposes the seed and swaps two indices. The resulting linear equivalence preserves both dimensions without requiring monomial equivalence. The verification guide describes the other differences from the printed proofs and the separate finite checks.

\section*{Availability}
The \href{https://doi.org/\PaperDOI}{Zenodo deposit} for version \ReleaseVersion{}
(\PaperDate) contains the article and a supplement with the \LaTeX{} source,
Lean project, file inventory, statement correspondence, verification programs and reference outputs. The verification guide lists the external catalogue inputs and gives the commands to reproduce the calculations.

\section*{Use of generative AI}
Generative AI tools assisted with the mathematics, proofs, programs and text. The author is responsible for all content.

\end{document}

%% file: publication-style.tex
\usepackage{iftex}
\iftutex
  \usepackage{lmodern}
  \usepackage{unicode-math}
\else
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
  \usepackage{amssymb}
  \input{glyphtounicode}\pdfgentounicode=1
  \pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=-1
\fi
\usepackage{array,booktabs,url}
\usepackage{microtype}% T18
\usepackage[hidelinks,unicode]{hyperref}% T20

\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}

\makeatletter
\def\@textbottom{\vskip\z@\@plus.5\linespacing}

\def\section{\@startsection{section}{1}%
  \z@{1.5\linespacing\@plus.5\linespacing}{.75\linespacing}%
  {\normalfont\scshape\centering}}
\def\subsection{\@startsection{subsection}{2}%
  \z@{\linespacing\@plus.5\linespacing}{-.5em}%
  {\normalfont\bfseries}}
\def\thm@space@setup{%
  \thm@preskip=.7\baselineskip\@plus.2\baselineskip\@minus.2\baselineskip
  \thm@postskip=\thm@preskip}

\newcommand{\proofstep}[1]{\par
  \addvspace{.5\linespacing\@plus.7\linespacing}%
  \noindent{\normalfont\bfseries #1.}\hskip5\p@\@plus\p@\@minus\p@
  \ignorespaces}

\AtBeginDocument{\let\house@label\label \def\label#1#{\house@labeli{#1}}}
\def\house@labeli#1#2{\house@label#1{#2}\ifvmode\nobreak\fi}

\let\house@makecol\@makecol
\def\@makecol{\ifvoid\footins\else
  \dimen@\dp\@cclv \setbox\@cclv\vbox{\unvbox\@cclv\kern-\dimen@}\fi
  \house@makecol}

\let\house@mmeasure\mmeasure@
\def\mmeasure@#1{\house@mmeasure{#1}\global\dt@ptrue}

\AtBeginDocument{\let\glb@currsize\relax}

\def\@cite#1#2{{\@citestyle[\citeform{#1}\if@tempswa,~#2\fi]}}

\def\@settitle{\begin{center}\baselineskip14\p@\relax
  \bfseries\@title\end{center}}
\let\house@maketitle\maketitle
\def\maketitle{\edef\shorttitle{\expandafter\expandafter\expandafter
  \unexpanded\expandafter\expandafter\expandafter{\shorttitle}}%
  \house@maketitle}
\makeatother

\allowdisplaybreaks

%% file: metadata.tex
\newcommand{\PaperTitle}{Rational and real defects of Butson Hadamard matrices at a fixed level}
\newcommand{\ShortPaperTitle}{Rational and real defects}

\newcommand{\PaperAuthor}{Benedek Blackthorn}
\newcommand{\PaperDOI}{10.5281/zenodo.25658080}
\newcommand{\PaperORCID}{0009-0004-3906-2919}
\newcommand{\ReleaseVersion}{1.0.0}
\newcommand{\PaperAuthorNote}{Independent researcher.
  ORCID \href{https://orcid.org/\PaperORCID}{\PaperORCID}.
  Version \ReleaseVersion.
  DOI \href{https://doi.org/\PaperDOI}{\PaperDOI}.}
\newcommand{\PaperDate}{28 December 2026}
\newcommand{\PaperKeywords}{Butson matrices, complex Hadamard matrices, rational defect, tensor powers}

%% file: main.bbl
\begin{thebibliography}{99}
\bibitem{BanicaDefect} T.~Banica, \emph{First order deformations of the Fourier matrix}, J. Math. Phys.\ \textbf{55} (2014), \href{https://doi.org/10.1063/1.4855476}{doi:10.1063/1.4855476}. \href{https://arxiv.org/abs/1302.4153v3}{arXiv:1302.4153v3}.
\bibitem{BanicaInvitation} T.~Banica, \emph{Invitation to Hadamard matrices}, \href{https://arxiv.org/abs/1910.06911v9}{arXiv:1910.06911v9}.
\bibitem{BanicaMW} Banica and Codex, \emph{On deformations of McNulty--Weigert and other matrices}, \url{https://hexagonmath.org/pdf/2611.01260v1}.
\bibitem{Bengtsson} I.~Bengtsson, W.~Bruzda, \AA.~Ericsson, J.-\AA.~Larsson, W.~Tadej and K.~\.Zyczkowski, \emph{Mutually unbiased bases and Hadamard matrices of order six}, J. Math. Phys.\ \textbf{48} (2007), 052106. \href{https://arxiv.org/abs/quant-ph/0610161v3}{arXiv:quant-ph/0610161v3}.
\bibitem{CWT} M.~C\'ardenes Wuttig and J.~Tindall, \emph{A complete classification of complex Hadamard matrices of order six}, \href{https://arxiv.org/abs/2608.18053v2}{arXiv:2608.18053v2}.
\bibitem{Craigen} R.~Craigen, \emph{Equivalence classes of inverse orthogonal and unit Hadamard matrices}, Bull. Austral. Math. Soc.\ \textbf{44} (1991), 109--115, \href{https://doi.org/10.1017/S0004972700029506}{doi:10.1017/S0004972700029506}.
\bibitem{Dita} P.~Di\c{t}\u{a}, \emph{Some results on the parametrization of complex Hadamard matrices}, J. Phys. A\ \textbf{37} (2004), 5355--5374, \href{https://doi.org/10.1088/0305-4470/37/20/008}{doi:10.1088/0305-4470/37/20/008}.
\bibitem{EberhardGarzoni} S.~Eberhard and D.~Garzoni, \emph{Random generation with cycle type restrictions}, Algebr. Comb. \textbf{4} (2021), 1--25. \href{https://doi.org/10.5802/alco.149}{doi:10.5802/alco.149}.
\bibitem{HaagerupFive} U.~Haagerup, \emph{Orthogonal maximal abelian $*$-subalgebras of the $n\times n$ matrices and cyclic $n$-roots}, in \emph{Operator Algebras and Quantum Field Theory} (Rome, 1996), International Press, Cambridge, MA, 1997, 296--322. ISBN 1-57146-047-0.
\bibitem{Karabegov} A.~V.~Karabegov, \emph{A mapping from the unitary to doubly stochastic matrices and symbols on a finite set}, \href{https://arxiv.org/abs/0806.2357}{arXiv:0806.2357}.
\bibitem{Karlsson} B.~R.~Karlsson, \emph{Three-parameter complex Hadamard matrices of order 6}, Linear Algebra Appl.\ \textbf{434} (2011), 247--258. \href{https://doi.org/10.1016/j.laa.2010.08.020}{doi:10.1016/j.laa.2010.08.020}. \href{https://arxiv.org/abs/1003.4177}{arXiv:1003.4177}.
\bibitem{KLW} I.~S. Kotsireas, H.~Liu and A.~Winterhof, \emph{$k$-ary Legendre pairs}, 23 November 2026. \href{https://arxiv.org/abs/2611.31067v1}{arXiv:2611.31067v1}.
\bibitem{LOS} P.~H.~J.~Lampio, P.~R.~J.~{\"O}sterg{\aa}rd and F.~Sz{\"o}ll{\H o}si, \emph{Orderly generation of Butson Hadamard matrices}, Math. Comp.\ \textbf{89} (2020), 313--331, \href{https://doi.org/10.1090/mcom/3453}{doi:10.1090/mcom/3453}. Catalogue \href{https://doi.org/10.5281/zenodo.2585766}{doi:10.5281/zenodo.2585766}.
\bibitem{MRW} M.~Matolcsi, I.~Z.~Ruzsa and M.~Weiner, \emph{Systems of mutually unbiased Hadamard matrices containing real and complex matrices}, Australas. J. Combin.\ \textbf{55} (2013), 35--47. \url{https://ajc.maths.uq.edu.au/pdf/55/ajc_v55_p035.pdf}.
\bibitem{MatszangoszSzollosi} Á.~K. Matszangosz and F.~Sz\"{o}ll\H{o}si, \emph{A characterization of complex Hadamard matrices appearing in families of MUB triplets}, Des. Codes Cryptogr. \textbf{92} (2024), 4313--4333. \href{https://doi.org/10.1007/s10623-024-01503-w}{doi:10.1007/s10623-024-01503-w}.
\bibitem{McNultyWeigert} D.~McNulty and S.~Weigert, \emph{Isolated Hadamard matrices from mutually unbiased product bases}, J. Math. Phys.\ \textbf{53} (2012), 122202. \href{https://arxiv.org/abs/1208.1057v2}{arXiv:1208.1057v2}.
\bibitem{TadejTensor} W.~Tadej, \emph{Defect and equivalence of unitary matrices. The Fourier case}, \href{https://arxiv.org/abs/1310.8119}{arXiv:1310.8119}.
\end{thebibliography}
